\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Hausdorff stability of the helix]{Hausdorff stability of the helix\\ among connected sets of fixed length}
\begin{abstract}
We give a local form of the hull volume problem for spatial
continua. At fixed length the one-turn helix is a strict
local maximum modulo isometry, with deficit at least a
constant times squared Hausdorff distance to the isometry
class. We assume only closeness of the images. A measure
on polygon vertices and supporting normals controls the
cost of restoring misaligned pieces of a path. Retracting
all leaves at once reduces nearby trees to paths with a
strict saving per unit of removed length. The proof uses
the endpoint estimate of Paper 064 and the local $C^1$
inequality of Paper 069.
\end{abstract}
\maketitle

\section{Statement}
Use $T=2\pi$, $b=1/\sqrt2$ and
\[
      r(t)=(\cos t-1,\sin t,bt),\qquad 0\le t\le T .
\]
Write $H$ for its image, $\ell=T\sqrt{3/2}$ for its length,
$h:[0,\ell]\to H$ for its unit-speed parametrization
and $\tau=h'$. Use
\[
  W(E)=6\vol_3(\conv E),\qquad
  B=\frac{1}{3\sqrt3\pi},\qquad k=3B\ell^2 .
\]
Then $W(H)=B\ell^3$ and $k=T\sqrt3$.
Let $d(E)$ be the infimum of Hausdorff distance to
isometric copies of $H$.

\begin{theorem}\label{main}
There are constants $c,\delta>0$ such that every compact
connected $E\subset\R^3$ with $\mathcal H^1(E)\le\ell$
and $d(E)<\delta$ satisfies
\[
                       W(E)+c\,d(E)^2\le B\ell^3 .
\]
The statement includes images of rectifiable paths of
parametrized length at most $\ell$.
\end{theorem}
The isometry orbit is closed by compactness after bounding
translations. In particular equality in the helical volume
bound within this neighborhood requires an isometric copy.
Scaling gives the corresponding fixed length assertion at
any length.

The proof uses two earlier results. We state the precise
inputs, as both matter for the scope of the claim.
First, \cite{Free} proves a quadratic deficit for $C^1$
curves sufficiently close to $r$ after chord alignment,
rotation about the chord and parametrization by height.
Second, \cite{Var} proves an integral bound for the normals
on the family of rulings through either endpoint.
The latter uses a finite rational interval calculation.
No regularity of the competing continuum is assumed.

\section{A measure of first variation}
Let a finite labelled configuration span a three-dimensional
polytope. Triangulate each facet with its extreme vertices
and choose one label at each vertex. Give that label a
measure on the unit sphere by assigning it mass $2|F|$
at the outward normal of each incident triangle $F$,
where $|F|$ denotes area. Other labels receive zero.
Write $M_i$ for these nonnegative measures,
$G_i=\int n\,dM_i(n)$ and
\[
                       M=\sum_i\delta_{x_i}\otimes M_i .
\]
The total mass is six times surface area and $\sum_i G_i=0$.

For points moving affinely with velocities $v_i$, almost
every time admits such a triangulation with
\begin{equation}\label{variation}
                        W'=\sum_i G_i\cdot v_i .
\end{equation}
Indeed the signs of the finitely many affine minors are
fixed on finitely many open time intervals, ignoring
identically zero minors. Include minors of smaller orders
to track persistent coplanarities and coincidences.
There one may keep the same labels and triangulation.
Differentiating oriented cone determinants gives the
formula, since on the closed triangulation the terms
from oriented edges cancel. Equivalently, the normal
speed of a triangle is affine in barycentric coordinates
and each coordinate integrates to a third of area.
The volume is continuous and piecewise polynomial, so
the derivative can be integrated.

\begin{lemma}\label{limit}
Suppose the configurations have all labels at distance
$o(1)$ from $H$ and their hulls converge to $\conv H$.
Then $M$ converges weakly to the following measure,
independent of triangulations. On a ruling
$Y=(1-u)r(e)+u r(t)$ from $e=0,T$ put six times surface
area at its outward unit normal, distributing this mass
to $r(e)$ and $r(t)$ with weights $1-u,u$.
\end{lemma}
\begin{proof}
The two surfaces cover the reference boundary up to
area zero. At an interior ruling point the unique supporting
plane touches $H$ only at the two indicated points, as
proved in \cite{Var} by counting zeros of an affine
function on the helix. Use rays from a fixed interior
point. The radial points converge by the common inscribed
ball and Hausdorff convergence. On almost every ray the
triangle normals converge to the unique supporting normal
by compactness. The area density over solid angle is squared
radius divided by the radial direction cosine, uniformly
bounded by the same ball. In the integral of a continuous
test function, interpolate its values on the triangle
at the fixed triangle normal by barycentric coordinates
and multiply by six. This gives precisely the prescribed
measure. In any subsequential limit of the three vertices
and their coefficients all vertices with positive limiting
weight are reference contacts. Their total weights at
the two contacts are uniquely fixed by $Y$. Dominated
convergence proves the claim.
\end{proof}

Call the limit $M^*$ and denote its two endpoint restrictions
on the sphere by $M^*_0,M^*_\ell$, now indexed by arclength.
The spatial marginal has no other atoms. We need
\begin{align}
 \int_{h((s,\ell])\times S^2} n\,dM^*&=k\tau(s)
                  &&(0<s<\ell),\label{tail}\\
 \int (a\cdot n)_+\,dM^*_e(n)&\le k
                  &&(e=0,\ell,\ |a|=1).\label{ends}
\end{align}
For \eqref{tail}, the outward vector area elements are
$u n_e(t)\,du\,dt$ with $n_0=-r\times r'$ and
$n_T=(r-r(T))\times r'$. Thus the endpoint vector at
$\ell$ is $\int_0^T n_T=(0,\sqrt2 T,T)$. Adding the
interior tail starting at parameter $t$ adds
$2r(T)\times r(t)$, as required.
Equation \eqref{ends} is precisely the endpoint lemma
of \cite{Var}, since $6\int_0^1 u(1-u)\,du=1$.
Equality requires $a=-\tau(0)$ at zero and $a=\tau(\ell)$
at the other endpoint. In that direction $a\cdot n>0$
almost everywhere for the corresponding measure by the
strict positivity calculation in that lemma. Hence
\begin{equation}\label{sub}
 0\le M'\le M^*_e,\quad \left|\int n\,dM'\right|=k
                        \quad\Longrightarrow\quad M'=M^*_e .
\end{equation}

\section{Trimming a polygonal path}
First consider paths of length exactly $\ell$ parametrized
by arclength converging uniformly to $h$. Write $u_j$
for the velocities. They converge strongly in $L^2$ to
$\tau$, since integration by parts gives convergence of
$\int u_j\cdot\tau$ to $\ell$ and the speeds are one.
We prove a uniform quadratic deficit for these paths
when polygonal. All estimates below are uniform over
sequences with this convergence.

Choose a fixed small $\epsilon>0$. Subdivide to mesh
tending to zero, assigning times to all vertices. Call a
step bad when its unit direction has distance at least
$\epsilon$ from $\tau$ at its starting time. Their total
length $a_j$ tends to zero by strong convergence and uniform
continuity of $\tau$. Multiply all bad steps by the same
factor $z\in[0,1]$, keeping their positions in the list.
Every vertex remains uniformly close to its labelled
point on $H$, and the hulls converge uniformly in $z$.

\begin{lemma}
There exists $\xi>0$, depending on $\epsilon$, such that
for all sufficiently large $j$ the original and trimmed
paths satisfy
\[
                  W_{\rm original}\le W_{\rm trimmed}
                                      +(k-\xi)a_j .
\]
\end{lemma}
\begin{proof}
By \eqref{variation} it suffices to bound the scalar product
of each bad unit direction with the sum of $G_i$ over all
vertices after that step, including its terminal vertex.
Suppose along a subsequence these products approach or
exceed $k$ in the limit. Take limits of the unit direction
and starting time, denoted by $a,s$. Then
$|a-\tau(s)|\ge\epsilon$.
If $0<s<\ell$, the limiting vector is $k\tau(s)$ by
Lemma~\ref{limit} and \eqref{tail}, impossible. Indeed
labels converge uniformly to their assigned positions and
$h$ is a homeomorphism onto its image, with no limiting
atom at the cut. If $s=\ell$, the downstream measures
have a subsequential limit dominated by $M^*_\ell$.
By \eqref{ends} the product can reach $k$ only for
$a=\tau(\ell)$. At $s=0$ use the negative of the upstream
sum and $M^*_0$, again impossible. This proves a uniform
gap by compactness. Integrate from $z=0$ to $1$.
\end{proof}

We detail the consequence of \cite{Free} for the trimmed
path. For $l>0$ let $d_l$ denote distance to isometric
copies of $(l/\ell)H$. For a path of length $l$ near
$\ell$ whose velocity in normalized arclength time is
uniformly close in essential supremum to $h'$, with the
speed factor $l/\ell$ understood, one has
\begin{equation}\label{smooth}
                         W+c_1 d_l^2\le B l^3 .
\end{equation}
For smooth paths the chord normalization and axial change
of variable of \cite{Free} give the small graph perturbation
there. Its squared supremum is bounded by $T$ times the
squared derivative integral. The length difference from
the reference in these coordinates is also bounded by a
constant times the derivative norm, by the triangle
inequality. Thus the distance to the copy rescaled to
the actual length is bounded by that norm times a constant.
All scaling factors stay bounded above and below.
For polygonal paths smooth the velocities by convolution
after constant extension at the ends. They remain uniformly
close to the reference velocities for small smoothing
radius by uniform continuity of $h'$. Their integrals
converge uniformly and their lengths converge by $L^1$
convergence. The same constants therefore work.
The trimmed path compressed to arclength and rescaled in
time has the required proximity for small fixed $\epsilon$,
since the times shift by $O(a_j)$.

Now $B(\ell-a_j)^3+(k-\xi)a_j\le B\ell^3-\xi a_j/2$
for large $j$. The Hausdorff change of image is at most
$a_j$, and rescaling the comparison copy about one of its
points costs at most $a_j$ more. Thus
$d_{\rm original}\le d_{\ell-a_j}(\text{trimmed})+2a_j$.
Squaring proves the required uniform quadratic deficit
for the original polygonal paths.

The same bound holds for polygonal paths with length $l$
tending to $\ell$ from either side and images converging
to $H$, using $B l^3$ and $d_l$. Indeed normalize the
length by a dilation close to identity. After extracting
a subsequence the arclength parametrizations converge
uniformly to a one-Lipschitz surjection onto $H$.
This must be $h$ or its reverse. The portion between the
visits to the two ends already requires length $\ell$,
and the same argument on subarcs fixes the speed.
The preceding proof therefore applies after reversal if
necessary. This sequential argument gives uniform constants
on a neighborhood by contradiction.

\section{Simultaneous retraction of leaves}
Consider finite abstract trees realized by straight segments,
allowing geometric intersections. Length means the sum
over edges. Assume length at most $\ell$ and images tending
in Hausdorff distance to $H$. Choose two points tending to
the respective endpoints of $H$, subdividing edges as
necessary. The simple tree path between them has length
tending to $\ell$. Otherwise constant-speed parametrizations
on a common interval would yield a shorter limiting path
in $H$ joining its endpoints. Thus the length off this
distinguished path is $o(1)$.

\begin{lemma}\label{leaf}
For finite vertex configurations as in Lemma~\ref{limit},
the average of $|G_i|$ over any collection of at least
three distinct labels is bounded by $k-\xi'$ for some
uniform $\xi'>0$ and all sufficiently close configurations.
\end{lemma}
\begin{proof}
If the number of labels selected tends to infinity the average
tends to zero, since the total mass stays bounded. Otherwise
pass to a fixed number and limiting positions with weakly
convergent individual measures. The sum of these nonnegative
measures with their spatial labels is dominated by $M^*$.
Only endpoint limits can be nonzero, and each vector norm
is at most $k$ by \eqref{ends}. An average reaching $k$
would require every norm to reach $k$, so each limiting
measure would exhaust one endpoint by \eqref{sub}.
Two must use the same endpoint, contradicting domination.
This proves the asserted uniform bound.
\end{proof}

While the tree has at least three leaves, shorten every
leaf edge from its free end at speed one until an edge
vanishes. Delete vanished edges and repeat, retaining
degree-two vertices. Initial zero edges can be contracted.
This process has finitely many stages. When there are
$n\ge3$ leaves, at most two shrinking edges belong to the
distinguished path, since the remaining abstract subtree
meets that path in a connected interval or not at all.
As $n\le3(n-2)$, the total removed length $a$ is at most
three times the original length off the path. Thus $a=o(1)$,
and throughout the process the remaining tree stays close
to $H$, since every removed point is within distance $a$
of the remainder. Its vertices also approximate $H$:
subdivide initially at arbitrarily small mesh and keep
the subdivision vertices until reached. In particular the
hypotheses of Lemma~\ref{leaf} hold uniformly at every stage.
The process ends at a path of length $l\to\ell$.

During each stage \eqref{variation} bounds the rate of
volume loss in $W$ by $(k-\xi')n$ since only leaves move.
Integration and the path estimate give
\[
   W_{\rm tree}\le B l^3-c_2 d_l(\text{path})^2+(k-\xi')a .
\]
Here $a\le\ell-l$, and we may take $0<\xi'<k$. For $l$
close to $\ell$ this is at most
\[
          B\ell^3-c_2 d_l(\text{path})^2-\xi'(\ell-l)/2.
\]
Finally $d(\text{tree})\le d_l(\text{path})+2(\ell-l)$.
This gives Theorem~\ref{main} for finite trees by the same
squaring argument. All arguments apply along any sequence
approaching the reference. In particular if uniform constants
failed, take violations with $c=\delta=1/j$ and apply the
proof along the resulting sequence after near-optimal
isometries.

\section{Passage to continua}
A finite-length continuum admits an injective rectifiable
arc between any two distinct points \cite[Proposition 3.4]{AO}.
Join a finite net successively to the preceding tree by
such arcs, stopping at first contact. After subdivision the
arcs have disjoint interiors and total length at most the
length of the set. Replace them by inscribed polygonal
arcs, preserving attachment vertices and taking arbitrarily
small mesh in arclength. This gives finite trees of no
greater length converging to the continuum in Hausdorff
distance as the net spacing and mesh tend to zero.
Both $d$ and hull volume are continuous under this limit.
This proves the theorem.

The file \texttt{Item20Hausdorff.lean} checks the endpoint
count, interior angular gap, retraction rate inequality,
cubic comparison and scalar distance estimates. The contact
measure convergence, the geometric argument and the two
earlier inputs are not fully formalized.

\end{document}